\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage{booktabs,graphicx}
\usepackage[hyperfootnotes=false]{hyperref}
\usepackage[letterpaper,textwidth=6.85in,textheight=9in]{geometry}
\usepackage{times,natbib}
\usepackage{amsmath,amssymb,amsthm}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\pl}{\operatorname{polylog}}
\newcommand{\tc}{\mathrm{TC}^0}
\newcommand{\ac}{\mathrm{AC}^0}

\newcommand{\pre}{\operatorname{Pref}}

\newcommand{\tr}{\mathcal T}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\cotb}{\mathrm{C}}

\hypersetup{pdftitle={The Cost of Parallelizing Short Chains of Thought},pdfauthor={Zhonghan Wang},pdfsubject={Preprint}}
\begin{document}
\raggedbottom
\hypersetup{pdftitle={The Cost of Parallelizing Short Chains of Thought},pdfauthor={Zhonghan Wang}}
\twocolumn[\begin{center}
{\Large\bfseries The Cost of Parallelizing Short Chains of Thought\par}\medskip
\href{https://orcid.org/0009-0005-0318-3804}{Zhonghan Wang}\\
Independent Researcher\quad 28 December 2026
\end{center}\bigskip]

\begin{abstract}
When do generated bits give a causal Transformer more power than a single pass? For fixed depth and polylogarithmic width we prove a threshold at $\log\log n$. With no blanks in the source, every $O(\log\log n)$-bit chain can be removed without extra positions. Above that scale, up to logarithmic length, the worst-case number of blank positions needed to remove $b$ bits is exponential in $b$, even if the new decoder can choose any fixed depth. We obtain an exact inclusion criterion for short-chain classes. Our witness is a version of tree evaluation in $\ac$. We characterize its optimal causal depth up to constant factors. At fixed depth, with no blanks, one instance family requires and admits $\Theta((\log n)/k+\log\log n)$ intermediate $k$-bit words. Even a word that can name every possible trace cannot remove the need for multiple rounds. The proofs compile a prefix tree into causal attention, merge virtual attention rows inside a single row, and simulate all possible histories in an autoregressive communication game. The results hold for a fixed-point softmax and for real softmax with polynomial parameter bounds and inverse-polynomial margins on emitted decisions.
\end{abstract}

\section{What does a generated bit buy?}
A decoder has two ways to spend positions before giving an answer. It can generate symbols one at a time, using each symbol as new input, or run on a fixed sequence of blank symbols in parallel. In the second case every hidden state can still depend on the input. How many such positions can replace a short sequence of actual decisions?

For $O(\log n)$ binary decisions, enumerating possible continuations places the computation in constant-depth polynomial-size threshold circuits \citep{li,merrill}. That simulation leaves open the cost inside a decoder. A circuit may route arbitrary wires into every gate. A decoder must share its projections, respect the causal order and normalize attention over all preceding positions. Moreover, a simulation by enumeration gives no evidence that enumeration is necessary.

We obtain matching exponential orders for the worst-case number of additional positions. Write $\log$ for $\log_2$ and $f\ll g$ for $f=o(g)$. A model family has depth bounded independently of input length, total width $\pl(n)$ and either arithmetic model as specified in Section~\ref{sec:model}. We allow separate parameters at each length. The generated alphabet is binary unless explicitly enlarged in Section~\ref{sec:depth}. The final answer is one bit. The comparison allows the one-pass decoder to change all its weights and increase depth to any fixed constant.

\begin{theorem}[Price of eliminating feedback]\label{th:main}
Fix an integer budget $b=b(n)$ with $\log\log n\ll b\leq \frac12\log n$.
\begin{enumerate}
\item Every decoder using $b$ intermediate bits and no blanks has an equivalent causal one-pass decoder with $2^{b+1}-2$ blank positions, constant additional depth and polylogarithmic width.
\item There is a total function $F_b$ on $n$ bits, computed with $b$ intermediate bits and no blanks, for which any one-pass causal decoder of fixed depth $D$ needs at least $2^{c_D b}$ blanks for all sufficiently large $n$, for some $c_D>0$.
\item The same $F_b$ admits a constant-depth bidirectional Transformer with no extra positions. It has polynomial-size $\ac$ circuits.
\end{enumerate}
\end{theorem}

The lower bound holds even when the decoder retains some feedback. If it uses $t$ intermediate bits and $P$ blanks, then
\begin{equation}\label{eq:headline}
 t+\log(P+1)=\Omega_D(b).
\end{equation}
At the other end, $O(\log\log n)$ decisions can always be eliminated with \emph{zero} extra positions. If $\cotb(b)$ denotes computation with $O(b)$ intermediate bits and no blanks, for $0\le a,b=O(\log n)$ we obtain
\[
 \cotb(b)\subseteq\cotb(a)
 \quad\Longleftrightarrow\quad b=O(a+\log\log n).
\]
The log-log term comes from the amount of parallel speculation that fits inside one polylogarithmic row.

\paragraph{Where does depth enter?}
The witness has a table of values for each internal node of a complete binary tree. The leaves arrive last. A guess of the entire internal trace takes at most $b$ bits. A bidirectional network can use the input rows themselves to test guesses. In the causal model no record row sees the leaves. The required budget of decisions plus logarithmic parallel space is bounded below by $b/2^{O(D)}$ after including a $\log\log n$ allowance. Conversely, computing one more level from the leaves halves the number of remaining bits to guess. This gives a depth bound up to constant factors for a single function of the input, including growing depths (Theorem~\ref{th:depth}).

\paragraph{Proof strategy.}
For the upper bound, put candidate histories at physical positions. For the converse, put these same histories inside a protocol. A fixed history makes the suffix computable in the communication rounds of a single pass. The final player pays for all candidate histories in bandwidth. We embed the sequential composition lower bound of \citet{cpw} on one path of the tree. The argument needs a late query. It does not prove a depth lower bound for unrestricted pointer jumping.

\section{Computational model}\label{sec:model}
The original input consists of $n$ bits, one per position, with a final position available for the first prediction. A causal layer uses all $j\le i$ for row $i$, including that row. A bidirectional layer uses all positions. Either model returns its answer at the last position.

At a given $n$, a deterministic decoder has shared affine queries, keys and values, dot-product scores, multi-head attention and shared positionwise feed-forward blocks with ReLU and residual connections. Parameters can vary between layers. We count attention layers, with bounded-depth local blocks, and allow unused coordinates to be copied. Width includes the total dimensions of all heads, the residual stream and all local hidden units. Input embeddings add position vectors that depend on $n$ and the physical position, never on input content. A final threshold with a fixed tie rule returns a bit. There is no external interpreter. We allow nonuniform position tables on both sides and count every physical position. The direct constructions use positions for addresses and for fixed candidate strings. 

At an intermediate generation step, the predicted bit is appended with its own position vector. The model uses the same parameters on every prefix at this $n$, hence earlier states never change. A blank is appended without using a prediction. A schedule of $t$ predictions and $P$ blanks is fixed before reading the input. It can interleave the two types. A $b$-bit source in an elimination theorem has $b$ decisions and no blanks unless stated otherwise. Simulators and competitors may use their specified blank budgets. We count the positions before the final prediction, so the last answer contributes neither to $t$ nor to $P$. We work with polynomially bounded total length and total width. Unless specified otherwise, width is polylogarithmic and depth constant. Arbitrary input-dependent timing or external writes would provide an additional channel.

\paragraph{Two models.}
Results hold separately in the two models below. We never transfer a computation from one to the other.

\emph{Real.} Use ordinary real softmax, with parameters and embeddings bounded by $n^{O(1)}$ in absolute value. At each actually reached decision and final answer the scalar readout before threshold has distance at least $n^{-O(1)}$ from its threshold, uniformly over the inputs. No restriction is placed on the separation of internal scores or on unreachable predictions. This is a condition on a model's external bits.

\emph{Grid.}
We specify a version of finite-precision dense softmax for which both exact copying and communication accounting can be verified. Fix $p=p(n)=\Theta(\log(n+2))$ fractional bits, and polynomial magnitude bounds with $O(\log n)$ integer bits. The constants may be chosen per model family. Parameters, stored states, scores and projections are on the fixed-point grid. Products and sums inside affine maps and dot products can use exact widened accumulators before rounding. Round affine outputs and scores to the grid. Rounding is to nearest with ties toward $+\infty$. Use sufficient range to avoid overflow. In particular a finite set of polynomial factors can be accommodated by changing the integer range. The compiler keeps the source fractional grid, extending the integer range only.

For scores $s_j$ on one row and head let $a=\max_j s_j$, and define
\begin{equation}\label{eq:soft}
 u_j=\operatorname{round}(2^p e^{s_j-a}),\qquad
 y=\operatorname{grid}_p\left(\frac{\sum_j u_j v_j}{\sum_j u_j}\right).
\end{equation}
The exponent uses the natural base and the first rounding is to an integer. The second rounds each coordinate to the grid. Accumulate the two sums exactly. Their bit lengths are logarithmic, since $0\le u_j\le 2^p$ and a maximizing weight equals $2^p$. We specify the mathematical rounding of the stabilized exponential, without a claim about its cost on a particular processor.

\begin{lemma}[Two exchanges]\label{lem:merge}
For one query, a receiver can recover the exact head output from disjoint blocks of keys by two exchanges, with each block replying with $O((d+1)\log n)$ bits in total for value dimension $d$.
\end{lemma}
\begin{proof}
Each block returns its maximum score. The receiver computes the global maximum and sends it with the query. Each block now returns the two integer sums $\sum u_j$ and $\sum u_j(2^p v_j)$ for this shift. Add across blocks and round the final ratio once. Empty blocks send a flag.
\end{proof}
For the real model, approximate these summaries to $n^{-O((D+1)^2)}$ error. The softmax derivative has norm at most two from maximum norm to $\ell_1$, and all states at layer $i$ have magnitude $n^{O(i+1)}$ by convexity. The resulting overhead in message length is $O((D+1)^2)$, absorbed in the depth bound. Appendix~\ref{app:errors} proves the error estimate.

Merely storing activations in logarithmic space per scalar does not imply this lemma. In particular we have not assumed associativity of arbitrary floating-point accumulation.

\paragraph{Local operations.}
Boolean conjunction, disjunction and selection on polynomially bounded integers can be formed by constant-depth ReLU maps on grid inputs. For example $\max(0,x)-\max(0,x-1)$ thresholds integer $x$ at one. Rescaling tests grid values. A position vector can mark a binary address. With binary vectors $a,b$, the number of mismatches is a dot product of $(a,1-a)$ with $(1-b,b)$. Giving each mismatch a negative score penalty exceeding $p+4$ makes all nonmatches round to zero when there is a match of score zero. In real arithmetic a gap $n$ and a clipped ramp give exact Boolean lookups. We give the grid proofs first. Appendix~\ref{app:real} gives the corresponding real arguments, including the external margin condition.

\section{A causal simulation with shared prefixes}\label{sec:tree}
We first remove $h$ trailing binary decisions of a blank-free $b$-bit decoder, $0\le h\le b=O(\log n)$. Keep the first $b-h$ generated bits. Call the resulting tape the stem, and its final position the root. For $h=0$ do nothing.

\begin{theorem}[Prefix simulation]\label{th:tree}
For $h>0$, append one identical blank for every nonempty binary string of length at most $h$, in increasing order of length, with ties in lexicographic order. A causal Transformer of depth $D+O(1)$ and polylogarithmic width exactly preserves the answer of the depth-$D$ source. The number of blanks is $2^{h+1}-2$.
\end{theorem}
\begin{proof}
An appended position $v$ represents a candidate prefix. Its initial position data specify its length, bits, last bit and the source position vector at its virtual index $|\mathrm{stem}|+|v|$. Its source coordinates are initialized as if its last bit were the newly generated token there. Original positions retain their ordinary input embeddings. This is just a choice of position vectors, since the extra input symbol is fixed. Independent coordinates retain the tags through all layers. Prefixes can coexist because the source embeddings always refer to virtual indices.

For a blank $u$ let $K_u$ have two indicator coordinates for each level $j\le h$, recording whether its $j$-th bit is zero or one. Both entries are zero for $j>|u|$. Stem keys have all entries zero. A blank query $v$ uses a vector $Q_v$ with the two indicators interchanged, again zero past $|v|$. Consequently, among physically visible keys,
\[
 Q_v^\top K_u=0
 \quad\Longleftrightarrow\quad
 u\text{ is a prefix of }v
\]
for blanks $u$. Physical order supplies the length comparison. Stem keys always pass. Add $-A Q_v^\top K_u$ to the source score in every head by concatenating coordinates. If the magnitude of source scores is at most $S$, choose an integer $A>2S+p+6$. One may use the full score range bound for cross-branch pairs. Every extraneous key then lies more than $p+5$ below an allowed maximum and has zero rounded weight. The maximum and all weights on the path are exactly preserved. No extra attention mask is used.

Induct on layers. Stem states agree by causality. At $v$ the inputs to each head on the allowed path equal those of the source on the stem followed by $v$. The observation above gives identical normalized outputs. The shared local block reproduces the source update while preserving auxiliary tags. Hence every node, including the root, holds the next-bit prediction of the corresponding source prefix.

It remains to select a leaf using the network itself. Give the root level zero. At each leaf, $h$ heads read the prediction of its ancestor at each level $0,\ldots,h-1$. Penalize a wrong level, a mismatching bit or a nonroot stem key. Each desired ancestor is unique. The leaf compares the predictions with its bits and takes their conjunction. Exactly one leaf passes by determinism. A final head at the last physical row selects the passing leaf's prediction via a binary score gap. The added layers can pass through the original prediction on the stem so that retained generation steps are unchanged. All added tags, heads and local tests use polylogarithmic width. The largest score penalty is polynomial.
\end{proof}

For example, eliminating three decisions needs fourteen blanks. The length-three row $101$ computes with the stem and rows $1,10,101$. The row $100$ can precede it physically without affecting its denominator. A conditional computation tree therefore fits inside a single causally ordered sequence. Each ordinary row of the original input is represented only once.

\paragraph{What is shared.}
One can prune the tree to the nonempty prefixes of any input-independent cover of possible continuations at a given length. The true path remains present. A false path fails at its first disagreement. This saves positions when decisions are correlated. Supplying an arbitrary such cover as nonuniform data could be expensive. Our universal bound uses the full, input-independent tree.

\section{Tree evaluation with the leaves last}\label{sec:task}
Our witness is a record encoding of binary tree evaluation \citep{cook}. It is a total Boolean function $F_b$ for each integer $1\le b\le\frac12\log n$. Both the height and the word size are part of the input. The description is independent of the competing decoder. Unlike the usual space-complexity question about tree evaluation, the location of data will matter.

\paragraph{Definition.}
Let $w=\ceil{\log(n+2)}$. Split the string from the right into $4w$-bit blocks, ignoring any incomplete initial block. The last block is the instruction $(h,s,q,W)$. Each preceding block is a record $(j,x,y,z)$. All fields are unsigned $w$-bit integers. Missing instructions give answer zero. Require
\[
 h,s\ge1,\qquad (2^h-1)s\le b,\qquad 1\le q\le s.
\]
Return zero if these tests fail. Number a complete binary tree from its root $1$, with children $2j,2j+1$. Its $2^h$ leaves receive consecutive $s$-bit words from $W$, least significant chunk first, left to right. They fit because $2^hs\le 2b$. For each internal node $j$ let
\[
 v_j=\left[\bigvee_{(j,v_{2j},v_{2j+1},z)\ \text{in records}} z\right]_s ,
\]
where shorter keys are zero-extended, the OR is bitwise, its empty value is zero, and $[\cdot]_s$ keeps the low $s$ bits. Return bit $q$ of $v_1$ from the low end. Records can be in any order. The OR only makes the task total. The lower bound will use exactly one record for every legal internal key.

\begin{lemma}[Checking a trace]\label{lem:alg}
$F_b$ admits a fixed-depth causal decoder with $b$ binary decisions and a fixed-depth bidirectional Transformer on the original input, both of polylogarithmic width. It belongs to nonuniform $\ac$.
\end{lemma}
\begin{proof}
Gather the bits of each record at its last position by $4w$ heads addressed by physical index. Mark these ends. Given $(j,x,y)$, one head matches all three fields at marked ends. Include a zero-valued sentinel at position $n$ regardless of the key. All matching ends and the sentinel have score zero and all others are suppressed. Return the bits of $z$ in separate coordinates. Each nonzero coordinate before final rounding is at least $1/(n+1)$. Choosing $p\ge4w$ and thresholding recovers every OR bit. All positions needing the lookup can see the sentinel.

For causal generation, list internal nodes in decreasing index order, using $s$ bits per node, low bit first. At a prediction position read the instruction and previous decisions in parallel by address. Both children of the next node are available from $W$ or previous decisions. One lookup gives the next word, from which we output the appropriate bit. Recompute as necessary, fill unused steps with zeros and return the requested bit after the last step. Validity, addressing and word selection are constant-depth local computations (Appendix~\ref{app:format}).

For the bidirectional network, place all $2^b\le\sqrt n$ candidate strings in the position vectors of distinct original rows. Preserve their original data. Broadcast the instruction and check every candidate's internal equations in parallel by at most $b$ lookups per row. Require unused bits to be zero. Exactly one candidate passes on a valid instruction, by induction from the leaves. Select its answer at the last row, with a separate gate for invalidity.

Finally enumerate all valid shapes, output indices and candidate strings in a Boolean circuit. Equality tests, bitwise OR, and conjunction of all node tests have bounded depth with unbounded fan-in AND and OR. Disjoin the consistent cases with answer one. The size is polynomial.
\end{proof}

\paragraph{The useful cut.}
Compute the lowest $d$ internal levels from the leaves. The remaining trace has length
\[
 m_d=(2^{\max(h-d,0)}-1)s\le b/2^d .
\]
Each level costs one parallel set of lookups. The remaining guesses can be placed in distinct rows, in separate groups of heads, or generated as a chain. This gives a continuum of upper bounds in Section~\ref{sec:depth}.

\section{Paying for histories in bandwidth}\label{sec:lower}
Let $\tr$ be the set of possible tapes after the $n$ input bits, over all inputs of this length. A tape includes every generated bit and scheduled blank. Define
\[
 U=|\pre(\tr)|,\qquad \lambda=\ceil{\log w},
\]
counting the empty prefix and complete tapes. Thus direct prediction has $U=1$. With $t$ decisions and $P$ blanks, $U\le(1+t+P)2^t$. This bound can be very loose for repetitive decisions.

\subsection{The imported communication bound}
We use Definition~2.1, Section~3 and Theorem~4.1 of \citet{cpw}. The player order is $L,\ldots,1,0,-1$. Each player $i$ has $m_i$ input entries. In each epoch player $i$ supplies its old information to each earlier player $j>i$. Player $j$ returns a function of these two old states, using at most $2Bm_i$ bits. Only the requester adds the reply to its information. In particular an earlier block cannot keep an incoming request for a later round. Local computation is unrestricted.

\begin{lemma}[Communication lower bound, imported]\label{lem:cpw}
For integers $L,B\ge2$ there are domain sizes for the $L$ tables such that no deterministic $L$-epoch protocol of bandwidth $B$ computes the final index at player $-1$ for all tables, seeds and queries. Starting with player zero's seed $i_0$, the first map gives $i_1=z_1(i_0)$ and subsequent maps give
\[
 i_j=z_j(w_{j-1},i_{j-1}),\qquad 2\le j\le L.
\]
Player $j$ owns the $m_j$ entries of $z_j$. Player $-1$ owns the tuple of fresh components $w_j$, with $m_0=m_{-1}=1$. All indices and individual components fit in
\[
 s\le C_0\,8^L(\log B+L^2)
\]
bits for a universal $C_0$. The size estimate follows from their equations (4)--(5), as detailed in Appendix~\ref{app:cpw}.
\end{lemma}

\subsection{An embedded path with fresh inputs}
Use $h=L+1$. Place the seed in the bottom internal node on the leftmost path, via one record whose two arguments are zero. At the $L$ nodes above it, in bottom-up order, place the $L$ tables. Their left child supplies the preceding index. For $z_1$ the right child supplies zero. For $z_j$ with $j\ge2$ the right subtree returns $w_{j-1}$ by left projections, starting at its leftmost leaf. All other leaves are zero. Thus the only variable parts of the final instruction are the fresh components in $W$ and the requested bit $q$. The right subtrees are disjoint.

Use zero-based index codes and complete every table to all $2^{2s}$ keys. Place all public entries, including every projection and completion, \emph{first}. Then place just the private entries in order $z_L,\ldots,z_1$, the seed entry and finally the instruction. Prepend any spare records with $j=0$. There is exactly one record per legal key. If $(2^{L+1}-1)s\le b$ this fits for large $n$: $s\le(\log n)/14$ for $L\ge2$, and at most $b\,2^{2s}$ records are needed. Importantly, a table's private portion has exactly $m_j$ records. The public entries see no private input.

\begin{lemma}[Suffix simulation]\label{lem:transfer}
In the grid model, suppose a depth-$D$, total-width-$M$ decoder solves $F_b$. For an embedding as above with $L=2D$, it induces an $L$-epoch protocol with bandwidth at most
\[
 C_1 U(M+1)w^3.
\]
Here $C_1$ depends only on the word-length and polynomial size bounds. One can count prefixes only on the embedded inputs, including all choices of $q$.
\end{lemma}
\begin{proof}
Give each table or seed player its $4w m_i$ private bit rows. Every player can recompute the public prefix locally at every layer by causality. The final player simulates all $s$ choices of $q$. For each such choice it keeps the $4w$ instruction rows and one virtual row for each nonempty possible tape prefix. A row uses the symbol and physical position of the last event of that prefix. Its earlier tape rows are exactly the proper nonempty prefixes. The prefix set may be hardwired by a nonuniform protocol, irrespective of the difficulty of finding the set. The final player holds at most $s(4w+U-1)$ rows.

At the start of each pair of epochs the states at the preceding layer are available. For every receiving row, run Lemma~\ref{lem:merge} in parallel over all heads. The receiver computes its own within-block terms, including the right path for a virtual row, and the public terms locally. After the first epoch the maximum is a function of the receiver's information, so it is available to every replying player in the second epoch. This reproduces the next state exactly. The response cost per pair of players per epoch is at most the receiver's row count times $O((M+1)w)$, because width counts all head dimensions. Divide by $m_i$ and use $s\le w$. Replies can be padded to a fixed length.

After $2D$ epochs the last player follows the schedule locally, looking up each predicted decision at the current prefix. Determinism keeps the path in the stored set. It returns the complete index by combining the $s$ final output bits. No additional exchange is required.
\end{proof}

\begin{theorem}[History lower bound]\label{th:hist}
For every family solving $F_b$, even with depth $D\ge1$ varying with $n$ and polynomial width $M$,
\[
 b\le C\,64^{2D}\big(\log U+\log(M+1)+\lambda\big).
\]
The constant $C$ is independent of $D,n,b$, given the word-length or real-model bounds and size bounds.
\end{theorem}
\begin{proof}
Use $L=2D$ and $B=\max(2,\ceil{C_1U(M+1)w^3})$. If $(2^{L+1}-1)s\le b$ for the size in Lemma~\ref{lem:cpw}, the embedding and Lemma~\ref{lem:transfer} contradict that lemma. Hence
\[
 b< 2^{L+1}C_0\,8^L(\log B+L^2).
\]
Here $\log B\le\log U+\log(M+1)+3\log w+O_{\mathrm{family}}(1)$ before the real correction, so the leading coefficient of $\log U$ is uniform at fixed depth. Use $L^2\le4^L$ and $\log B=O(\log U+\log(M+1)+\lambda)$. In the real case include $(D+1)^2$ in $B$ as in Appendix~\ref{app:errors}. Its logarithm is absorbed by $L^2$. The implication uses only the case in which the embedding fits. At larger depths the displayed necessary condition may become vacuous. The simulation error is controlled independently within the real model in Appendix~\ref{app:errors}. All embedding size conditions hold uniformly for large $n$ when the premise holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} and \eqref{eq:headline}]
Apply Theorem~\ref{th:tree} with $h=b$ and Lemma~\ref{lem:alg}. At fixed depth and polylogarithmic width, Theorem~\ref{th:hist} gives $\log U\ge c_D b-O_{\mathrm{family}}(\lambda)$. For $b\gg\lambda$ use $\log U\le 2t+\log(P+1)$. With $t=0$ we have $U=P+1$, giving part 2 after decreasing $c_D$.
\end{proof}

\section{Bits and rounds of feedback}\label{sec:depth}
Suppose a decision can write a $k$-bit word in one position, $1\le k=O(\log n)$. Its bits are predicted simultaneously and supplied as the next embedding. The final answer is still binary. This includes $k=1$. Equivalently for our constructions, one can use a vocabulary of size $2^k$ with an affine argmax readout and the codeword as embedding (Appendix~\ref{app:words}). The vocabulary table is separate from internal width.

\begin{theorem}[Joint depth bound]\label{th:depth}
Allow at most $t$ words, at most $P$ blanks and width $m\,\pl(n)$ for $m\ge1$. Budgets are polynomially bounded. Put
\[
 J=\lambda+\log(P+1)+\log(m+1)
\]
and $\log^+x=\max(0,\log x)$. The optimal positive depth per pass for $F_b$ is
\begin{equation}\label{eq:depth}
 \Theta\left(1+\log^+\frac b{tk+J}
 +\frac{\log^+(b/J)}{t+1}\right).
\end{equation}
One family attains this order. Every solving family satisfies the lower bound for all sufficiently large $n$, with constants depending only on its model bounds.
\end{theorem}
\begin{proof}
\emph{Two simulations.} Run the history simulation with $U\le(1+t+P)2^{tk}$. Theorem~\ref{th:hist} gives $b\le C64^{2D}(tk+J)$. Alternatively run the protocol on the actual tape, one pass at a time. The final player knows which word to append at the end of each pass. It pays $2D(t+1)$ epochs but holds at most $s(4w+t+P)$ rows. Embedding a path for that many epochs gives
\[
 b\le C'64^{2D(t+1)}(J+\log(t+1)).
\]
For $t\le w$ the extra logarithm is $O(J)$. For $t>w$ the last term of \eqref{eq:depth} is bounded. Taking logs and using $D\ge1$ proves necessity.

\emph{Writing frontiers.} Let $J_0$ be the largest of $\lambda,\floor{\log(P+1)},\floor{\log(m+1)}$. Compute the lowest $r=\ceil{\log^+(b/J_0)}$ levels, stopping at the root. Guess the remaining at most $J_0$ bits in parallel, using positions if $P$ gives the maximum, and width otherwise.

Process the bottom levels in groups of $d$ per pass. Between groups, write all node values on the current frontier, in consecutive $k$-bit chunks. At each chunk recompute that group from the preceding saved frontier. There are fewer than $r/d$ intermediate frontiers for $r>0$. The $i$th needs at most $\ceil{2b/(2^{id}k)}$ words. When $tk\le J$ use $d=\max(1,r)$ and no feedback. Otherwise take
\[
 d=\max\left(1,\ceil{2r/(t+1)},\ceil{\log(8b/(tk))}\right).
\]
Rounding uses at most $t/2$ words of overhead, and the geometric sum before rounding is at most $4b/(2^d k)\le t/2$. The final pass includes the parallel guess check. This gives depth $O(1+d)$ as required. Appendix~\ref{app:words} details the fixed schedule and the two protocols.
\end{proof}

At $b=\floor{\frac12\log n}$ with no blanks and polylogarithmic width, direct depth is $\Theta(\log\log n)$. At fixed depth the necessary and sufficient number of intermediate words, up to constant factors, is
\[
 \Theta\big((\log n)/k+\log\log n\big).
\]
Even an alphabet large enough to name every trace in one word requires a growing number of decisions.

\section{Packing virtual positions into width}\label{sec:pack}
Can width alone replace a short tape? A head over the real prefix returns an average. Its normalization is lost, yet the weights of the virtual keys must be included in that same normalization.

\begin{theorem}[Packing]\label{th:pack}
At fixed depth, any decoder with $t+P=\pl(n)$ scheduled positions can be simulated with $t$ decisions and zero blanks. Width remains polylogarithmic. The grid compiler preserves fractional precision, allowing extra integer range.
\end{theorem}
\begin{proof}[Construction]
Keep rows $1,\ldots,n-1$ unchanged. At each row $n+i$, store row $n$ and all virtual slots preceding the next decision or answer. The $i$ decision bits can be read at their physical addresses. Simulate one source layer at a time, using separate heads for each virtual query. Earlier packed rows are excluded from the simulated prefix.

\emph{Real model.} For one query choose $a$ within two of the largest virtual score. Write $R$ for the sum of exponentials over the real prefix. Include an anchor of score $a$ at position $n$. By returning an indicator in one channel and the real values in the others, read
\[
 y_0=\frac{e^a}{R+e^a},\qquad
 y_1=\frac{\sum_{j<n}e^{s_j}v_j}{R+e^a}.
\]
Up to negligible leakage, these are ordinary head outputs. Put $E_i=e^{s_i-a}$ on virtual keys. The desired merged output is
\[
 \frac{y_1+y_0\sum_i E_i v_i}{1-y_0+y_0\sum_i E_i}.
\]
Even when $y_0$ is exponentially small, the denominator is bounded below by a positive constant. Appendix~\ref{app:real-ops} implements the arithmetic with two-key softmax heads and polynomially bounded coefficients. Inverse-polynomial accuracy suffices at fixed depth.

\emph{Grid model.} Let $G=2^p$ and use the exact complete maximum as anchor score. Recover the maximizing real key with a magnified dot product and index tie breaking. For one coordinate let $M=\sum_{j<n}u_j(Gv_j)$ and $R=G+\sum_{j<n}u_j\le L$. Give the anchor value $(A,0)$ and real rows $(0,AGv_j)$ with $A=8L^2$. The outputs $z_0,z_1$ approximate $AG/R,AM/R$ to within $1/(2G)$. Recover $R$ and $M$ by rounding $AG/z_0$ and $z_1R/A$, respectively. The errors are at most $R^2/(AG^2)$ and $R/(2GA)$. Two-key heads recover the individual virtual weights the same way. Appendix~\ref{app:packing} implements the integer operations and completes the induction for both layouts.
\end{proof}

\begin{theorem}[Sharing guesses across rows and heads]\label{th:product}
For $b=O(\log n)$, for any $t\le b$ retain the first $t$ decisions. With at most $P$ blanks there is a simulation of any such blank-free $b$-bit decoder with fixed depth and width
\[
 \ceil{2^{b-t}/(P+1)}\,\pl(n).
\]
\end{theorem}
\begin{proof}
Assign each full continuation to one of $P+1$ rows, starting at the final retained position, balanced to within one. In each row use a separate copy of the packing construction per assigned continuation, with the candidate bits in position data. Each copy has only $O(\log n)$ slots. Test its predictions against the candidate and select the unique consistent output first within rows and then across rows. The real proof uses the first divergent bit as in Appendix~\ref{app:real-tree}. Detailed wiring is in Appendix~\ref{app:product}.
\end{proof}

\section{The short-chain hierarchy}\label{sec:budget}
For nonnegative integer budgets $s,b=O(\log n)$ and $p_0,m_0=n^{O(1)}$, let $\mathcal H(s,p_0,m_0)$ allow $O(s)$ decisions interleaved with at most $(p_0+1)^{O(1)}-1$ blanks, and width $(m_0+w)^{O(1)}$. The exponents are fixed per family. Write $\cotb(b)=\mathcal H(b,0,0)$, so it permits no blanks. Put
\[
 \rho=s+\log(p_0+1)+\log(m_0+w).
\]

\begin{theorem}[Universal replacement]\label{th:replace}
For either model at fixed depth, allowing the depth constant to change,
\[
 \cotb(b)\subseteq \mathcal H(s,p_0,m_0)
 \quad\Longleftrightarrow\quad b=O(\rho).
\]
If containment fails, there is a witness in $\ac$.
\end{theorem}
\begin{proof}
Suppose the source uses $k\le A\rho$ decisions for an integer constant $A$. Retain $\min(k,As)$ decisions and set $P=(p_0+1)^A-1$. Theorem~\ref{th:product} needs at most $\ceil{(m_0+w)^A}$ copies per row, within the width budget.

Conversely, if $b/\rho$ is unbounded, select lengths along which it diverges. Set $b'=\min(b,\floor{(\log n)/2})$. Since $b=O(\log n)$ the ratio $b'/\rho$ still diverges there. Use the same family $F_{b'}$ at all lengths, with zero answer when $b'=0$. Lemma~\ref{lem:alg} gives the source. Every candidate target has $\log U+\log(M+1)+\lambda=O(\rho)$. Theorem~\ref{th:hist} contradicts this along the chosen lengths at that target's fixed depth. No choice of one hard input simultaneously for all depths is needed.
\end{proof}

\begin{corollary}[Exact threshold]\label{cor:hier}
$\cotb(b)\subseteq\cotb(a)$ exactly when $b=O(a+\log\log n)$. In particular $\cotb(b)=\cotb(0)$ exactly when $b=O(\log\log n)$.
\end{corollary}
This follows by setting $p_0=m_0=0$. For example $(\log n)^{1/3}$, $(\log n)^{1/2}$ and $\log n$ give two strict inclusions. A one-pass hierarchy for blank positions follows in Appendix~\ref{app:product}.

\paragraph{Word hierarchies.}
For simultaneous $k$-bit outputs let $\cotb_k(u)$ count $O(u)$ intermediate words without blanks. In the range $u=O(w/k+\lambda)$, Theorem~\ref{th:words} gives
\[
 \cotb_k(u)\subseteq\cotb_k(v)
 \ \Longleftrightarrow\ u=O(v+1+\lambda/k).
\]
The constant term matters. A bounded number of words can be simulated by extra layers even when enumerating their values would take polynomial width. This statement uses $k$ simultaneous thresholds, without an arbitrary vocabulary search in the local computation.

\paragraph{Query visibility.}
\label{cor:vis}
For $b=\floor{\sqrt{\log n}}$, Theorem~\ref{th:main} gives a family in $\ac$ computable in a single bidirectional pass but outside the union of fixed-depth one-pass causal decoders, without extra positions on either side. This gives no containment in the reverse direction.

\paragraph{What the history count measures.}
Suppose a decoder uses $q$ binary outputs but the possible tapes are restricted to strings with at most $h$ ones. With a fixed blank schedule its history count satisfies
\[
 U\le (1+P+q)\sum_{i=0}^{h}\binom qi .
\]
Thus long repetitions may buy space while providing few distinct histories. This observation concerns support, not Shannon entropy under any given distribution.

\section{Relation to prior bounds}
\paragraph{Short reasoning and enumeration.}
\citet{li} and \citet{merrill} use enumeration to obtain circuit upper bounds. Tree attention in Medusa \citep{medusa} verifies candidate continuations with a specialized visibility pattern. Our simulation keeps the target a causal decoder and uses a separate row for each prefix, sharing the original data and its states. The lower bound uses the opposite direction of simulation: if the decoder has few different histories, an autoregressive protocol can afford them all. The hierarchy of \citet{le} separates budgets $r$ and $r^{1+\epsilon}$ for $r\ge n$ using time simulations and padding in a saturated-attention setting. Our short range and numerical model differ. \citet{amiri} obtain task-dependent lower bounds for unique hard attention. The dense heads here can aggregate all keys.

\paragraph{Padding.}
\citet{london} establish a strict separation at bounded precision and discuss the logarithmic case. \citet{padded} and \citet{svete} characterize polynomially padded models with specified arithmetic and uniformity assumptions. We price additional positions inside a causal model. The proof depends on the placement of the query and on the arithmetic in Section~\ref{sec:model}. It does not settle an unmasked padding conjecture or identify our unpadded class with a circuit class.

\paragraph{Autoregressive communication.}
The underlying unconditional hardness is due to \citet{cpw}. Their depth-specific separations use different instances for different depths. \citet{arun} also transfer this bound by expanding local copies, with a bandwidth overhead proportional to multiplicity. We charge an entire tree of possible suffixes to the query player. One path embeds the original, unevenly sized tables inside a complete binary tree. Its description and its two positive algorithms do not depend on the depth being ruled out.

\paragraph{Multi-hop tasks.}
\citet{sanford} give a one-layer chain lower bound and a conditional logarithmic-depth lower bound for multi-hop induction. \citet{xie} compare loop schedules on a layered pointer problem. The final leaves in our task supply fresh information to a path. It preserves the late information required by the communication argument. It gives no unconditional depth law for ordinary pointer jumping, iterated group products or graph connectivity.

\section{Limitations}
The result is deterministic and worst-case. The hard input may use a small active suffix of a much longer collection. Many early records are fixed in the reduction. We do not claim hardness on random tables or for typical queries. The order of the records is unconstrained in the definition, so one difficult order suffices. The comparison counts positions. A dense layer on $n+P$ positions may have a very different implementation cost from $b$ cached decoding steps. Position data in the compiler specify the tree. We allow nonuniform models and do not establish length generalization for one trained set of weights.

The constants hidden in $\Omega_D$ deteriorate rapidly. Our two bounds have the same exponential order. They do not give a sharp base or a universal marginal exchange rate for a single extra bit. Grid packing uses extra integer range and local rounding. Real packing assumes a margin on actual emissions. Finally, the communication reduction does not justify a claim for unrestricted real arithmetic, stochastic generation, adaptive outside controllers or every hardware softmax kernel.

\section{Conclusion}
A causal decoder can run a tree of candidate histories in a single pass. For a family of late instructions this exponential expenditure is unavoidable in order, even though all paths can be checked by shallow Boolean circuits. The count of distinct prefixes links a concrete execution resource to a communication lower bound.

\clearpage
\section*{Impact Statement}
This work compares exact computation under different inference budgets. Its lower bounds apply to deliberately chosen sequences. They do not identify when an actual language model needs verbal reasoning or when replacing it with blank tokens would save energy. Applying worst-case position counts as deployment forecasts could lead to wasteful resource decisions.
\section*{AI Disclosure Statement}
Zhonghan Wang directed the research, set its objectives and verification criteria, and takes responsibility for the paper. Generative AI was used extensively for problem formulation, literature searches, mathematical reasoning, proof drafting, implementation of finite checks, and manuscript preparation. Separate AI reviews examined the lower and upper bounds. The scripts check finite cases only.
\bibliography{references}
\bibliographystyle{plainnat}
\clearpage
\onecolumn
\appendix
\section{Encoding and parallel lookups}\label{app:format}

Each length has nonuniform parameters. Fix the number of full records by $n$, independently of the instruction. Positional tags indicate record ends, the last input position, the $4w$ instruction positions, indices of physical rows, and the roles of extra positions. Use separate coordinates for these tags and for the input bit. A designated receiver can read a specified earlier bit using the paired equality coordinates of Section~\ref{sec:model}. All reads required before a decision are from visible addresses. Heads that do not need to read may request a known visible address and ignore the result. At the last bit of a record, $4w$ heads read that entire record including its current bit. At any receiving position $i\ge n$, the same procedure can access the instruction. In the bidirectional case all receiving rows can access it. Each key used for a table lookup at a record end contains the three paired fields of its record. At the sentinel the paired coordinates are all zero. At all other positions, which include the internal bits of records, use an additional penalty flag. The sentinel and the unmarked rows have zero value. Gating a field by a binary flag has constant local depth. Thus no query-dependent matching operation is required inside a stored value.

There are at most $w^3$ choices of valid $(h,s,q)$, including all when $h$ is given by a full $w$-bit field. Test each triple by bit equality with its fixed code. An invalid instruction activates no triple. For a valid triple the leaf addresses, low-bit truncations, reverse node order, child locations, simultaneous lookup slots, bit-stage indices and output selection are fixed wiring. Reserve the maximum number of slots and multiplex using the triple indicators. A mask bit can reset an unused slot to zero. This uses only polynomially many gates in $w$. The same applies to processing several bottom levels in Theorem~\ref{th:depth}: a fixed layer processes equal heights above the leaves, and the height flag preserves any finished root. The surviving internal nodes have precisely the indices $1,\ldots,2^{\max(h-d,0)}-1$. Their children just outside this set have been computed already or are leaves. The upper trace therefore uses the same verification or prediction code.

For decision schedules the readout at physical position $n+i$ can request all $i$ previously generated bits, using at most $b$ addressed heads. Future reads are disabled or request address $n$. Given fixed $(h,s,q)$ and the physical count $i$, the next word and bit, including the dummy steps, are fixed. For guesses held in the position vectors, only designated guess rows can pass. Unused guess bits must be zero. If invalidity or an empty residual tree would leave no useful selected answer, gate the selection out and return zero or the computed root as appropriate. Width counts all projections and local hidden dimensions but does not charge each occurrence of a shared parameter at a different row.

\section{Communication parameters and input order}\label{app:cpw}

We use the communication theorem from the arXiv text of \citet{cpw}, not the numerical simulation from that work. In its notation choose $Hdp=B$, and write
\[
 K=(BL)^8 8^{2L^2},\quad
 m=K^{1+\sum_{\ell=0}^{L-1}8^\ell},\quad
 n_\ell=K^{4\cdot8^{L-\ell-1}}\ (1\le\ell<L),\qquad
 N_\ell=m\prod_{j=1}^{\ell} n_j.
\]
We use the product index in (5) of \citet{cpw} as required by the pairing in (6). The seed has $m=N_0$ possibilities, and $z_j$ is an arbitrary map from $[N_{j-1}]$ to itself, with $m_j=N_{j-1}$ entries. Its input for $j>1$ is a pair in $[n_{j-1}]\times[N_{j-2}]$, using the public bijection in the definition of the problem. The final player's one input entry contains all the fresh components. Only their individual bit lengths matter in our encoding. The sum of the exponents of $K$ defining $N_{L-1}$ is at most $3\cdot8^L$. Also $\log K=8\log(BL)+6L^2$. Thus one may take $s=\ceil{\log N_{L-1}}$ and $C_0=100$ in Lemma~\ref{lem:cpw}. All indices use zero-based binary encodings of the original one-based sets. Only the communication theorem requires all $s$ output bits. The parallel requests for each bit are charged for explicitly in Lemma~\ref{lem:transfer}.

To make the path embedding explicit, write $a_j=2^{L-j}$ for $0\le j\le L$. These are the leftmost internal nodes from bottom to top. Node $a_0$ has the private value $i_0$ on $(0,0)$. The private records of $a_1$ are indexed by $(x,0)$ with $0\le x<N_0$. For $j\ge2$ the private records of $a_j$ are indexed by $(x,y)$ with $0\le x<N_{j-2}$ and $0\le y<n_{j-1}$. Their values are the output codes at the corresponding $(y,x)$ in the original map. Public completion gives zero on the other keys of the path nodes. Other internal nodes have table $(x,y)\mapsto x$. In the subtree rooted at $2a_j+1$ put the component for $a_j$ in the leftmost leaf, zero for $j=1$. These subtrees partition the leaves outside the seed pair. No table player learns a fresh component. This prescription of addresses is independent of all private data.

The communication lower bound is for the pairwise, two-directional exchange specified in Section~\ref{sec:lower}. The replies are bounded, requests convey the requester's old transcript, and the answering party does not save a request in its own transcript. Public rows computed before the first private record cannot depend on any private input. Public rows \emph{after} a private block would generally be receivers and could not be treated this way. This distinction is why the order of the completion records is part of the proof.

\section{Implementing the packing theorem}\label{app:packing}

\paragraph{Local computation on grid words.}
In this proof $\operatorname{round}(z)=\floor{z+1/2}$. We explain why a local block can use Boolean arithmetic on the stored grid without a bit-extraction primitive. A Boolean majority on polylogarithmically many inputs uses an affine sum and the difference of two ReLUs at consecutive integer thresholds. Copying signed grid values through hidden layers uses positive and negative parts. Consequently any constant-depth polynomial-size majority circuit on $\pl(n)$ bits can be run in a local block of $\pl(n)$ width. We use the standard $\tc$ arithmetic results for iterated addition, products and division \citep{hesse}. They apply to input bit lengths polynomial in $\log n$. Signed comparisons, maximum among polynomially many words in this bit length (with index tie breaking), and nearest-integer division using a remainder comparison follow as well. All intermediates used here have polynomial magnitude in $n$ or are bit strings of polylogarithmic length.

To convert a grid scalar $x$ to bits, form the signed integer $X=Gx$. For $0\le j\le p$ compute
\[
 q_j=\operatorname{round}(X/2^j)
     = G\,\operatorname{grid}_p\big((2^{-j}X)/G\big)
\]
in parallel. The inner multiplication by $2^{-j}$ is exact because $X$ is integral. The second uses coefficient $1/G$ and rounds to the grid, and the outer integer multiplication is exact. These are separate affine operations. Each $d_j=q_{j-1}-2q_j$ belongs to $\{-1,0,1\}$, as is seen by writing $X/2^j=q_j+e$ with $-1/2\le e<1/2$. Thus signs and magnitudes of the $d_j$ are Boolean threshold tests. The identity
\[
 X=2^p q_p+\sum_{j=1}^p 2^{j-1}d_j
\]
is exact. Repeat on $q_p$ for a constant number of blocks. The final quotient is zero for large enough $n$ since $p=\Theta(\log n)$ and $|X|\le n^{O(1)}$. This is a telescoping expansion, so double rounding of a quotient is harmless. Sum positive and negative parts by Boolean arithmetic to obtain a binary word. Conversely, binary words give grid values by an affine combination with coefficients that are signed powers of two down to $2^{-p}$. Finite exceptional lengths can use fixed circuits. This implementation uses the rounding of affine outputs in the model. A claim for exact, unrounded local real arithmetic would need a separate argument.

\paragraph{Layout.}
Denote the source schedule by $e_1,\ldots,e_{t+P}$. For $0\le i<t$ let $k_i$ be the number of events strictly before the $(i+1)$st decision, and let $k_t=t+P$. In physical row $n+i$ of the compiled decoder, the active virtual slots represent $n,n+1,\ldots,n+k_i$ of the source. Hardwire all source suffix position vectors, event types, decision indices and activity flags in the physical position data. They have total size $\pl(n)$ per row. One address head reads bit $n$, and one per available decision reads the corresponding physical bit at $n+j$, $1\le j\le i$. A missing address can default to $n$ and its result is ignored. Initialize each slot with its source embedding. The input symbols are retained in separate channels, independent of all hidden-state simulations.

Rows $1,\ldots,n-1$ run the original layers on their original causal prefixes. Each source layer is expanded into a bounded number of layers. Preserve all old states until the entire simulated layer is evaluated. A separate set of heads computes the ordinary updates on real rows. Their results on the packed rows are discarded. Auxiliary heads can use old real keys and values throughout the expanded layer. All projections are shared. Tags in position data distinguish real rows, row $n$, and later rows. A bounded scalar $|x|\le H$ can be gated by a bit $b$ using
$\operatorname{ReLU}(x-H(1-b))-\operatorname{ReLU}(-x-H(1-b))$.
Thus row-specific selection is a local computation. Inactive channels may use fixed dummy queries with valid denominators, with all unused arithmetic inputs set to safe constants before division. Any constant number of local preparatory maps can alternatively be placed in layers with unused attention.

\paragraph{Finding the shift without reading a logit.}
Consider one active virtual query $q$ and one head. Compute virtual keys and values and all visible virtual scores locally. These scores use the exact sum of products on the widened grid followed by the prescribed rounding. For $n\ge 2$ use a temporary head with real scores
\[
 C\left((n+1)G^2\langle q,k_j\rangle+j\right),\qquad 1\le j<n,\qquad C=p+8 .
\]
The dot products inside the parentheses, after scaling by $G^2$, are integers. Distinct such integers are ordered before the index breaks ties. The gap between the largest transformed score and every other real score is at least $C$. A scaled query, a constant coordinate paired with the physical index, and a tag for suppressing all nonreal keys implement these scores. Choose the penalty large enough to put every nonreal score at least $C$ below every real score. The temporary head has just one positive weight and returns that original key exactly. The map $x\mapsto\floor{Gx+1/2}/G$ is nondecreasing (ties after rounding are allowed), so this key also attains the largest rounded real score. Compare with all visible virtual scores to obtain $a$. In particular the artificial anchor in the next step is never used to determine the source shift.

\paragraph{Reading sums.}
Use the head of Section~\ref{sec:pack}, with $L=(4n+4t+4P+8)G$ and $A=8L^2$. Give physical row $n$ a special key with dot product $a$ by including $a$ as a coordinate of the query. Other nonreal keys are suppressed by an integer penalty. The maximum of the remaining scores equals $a$ even when all real keys have rounded weight zero. Therefore each real weight is exactly its weight for the full source row. Recover $R$ and all coordinates of $M$ as in the proof outline. Remove the anchor by setting $Z=R-G=\sum_{j<n}u_j$. For example, the division for $R$ can use numerator $AG^2$ and denominator $Gz_0$, both integers. Only a constant number of products of polynomially bounded integers is needed for each such calculation.

In parallel, allocate one temporary head to each visible virtual key, including the query's own key. Give physical positions $n$ and $1$ fixed selector keys and put $a$ and the desired virtual score $s$ into two query coordinates. Suppress all other keys. Return $A$ at $n$ and zero elsewhere. Since $s\le a$, the shift is $a$ and the recovered denominator is $G+\operatorname{round}(G e^{s-a})$. Subtract $G$. This uses the original attention rule itself, without assuming a local circuit for correctly rounded exponentiation. In all these heads a sufficiently negative score is available by taking a bound on every desired score magnitude and subtracting $p+8$ beyond it. The new score and value magnitudes are polynomial. Suppression applies only where intended, by key tags. There are at most quadratically many pairs in the number of virtual slots for each source head.

\paragraph{Completing a layer.}
For a slot with visible virtual indices $J$, put $X_j=Gv_j$ and compute the integer
\[
 \operatorname{round}
 \left(\frac{M+\sum_{j\in J}u_j X_j}{Z+\sum_{j\in J}u_j}\right)
\]
coordinatewise, and multiply by $1/G$. The denominator is at least $G$. This is exactly the source head output, including either side of a rounding tie. Copy the shared source local computation in each slot. An induction on source layers yields the correct state at every active slot given the physical decision bits. Read out the prediction in slot $n+k_i$. Induction on $i$ then yields the correct generated bits and final answer. In particular no future decision bit was used, and physical rows containing earlier decisions never act as unscheduled extra real keys. The simulation has constant overhead in layers per source layer, plus initialization and readout. The width and all position data per row remain polylogarithmic. This completes Theorem~\ref{th:pack}.

\section{Real softmax and external decisions}\label{app:real}

We establish the same theorems separately in the real model of Section~\ref{sec:model}. We use no internal noise assumption. All precision constants in the proof can depend on a family's bounds and on its readout margin. All forced tapes use the same bounded token embeddings, including hypothetical inputs at which the model would never arrive. We do not assume a margin there.

\subsection{Approximate emulation in the communication game}\label{app:errors}
Let $D\ge1$ be the depth at this length. There is an integer $c$, depending on the polynomial bounds and the maximum number of local affine stages per layer, such that all hidden coordinates up to layer $\ell$, even on a forced tape, have magnitude at most $n^{c(\ell+1)}$. Indeed an affine map increases the maximum of one and the coordinate bound by at most a polynomial factor. An attention head takes convex combinations of value vectors, irrespective of its scores. Dot products can be larger, but all scores are still bounded by $n^{O(D+1)}$.

For a vector of scores let $\pi$ be its softmax. Its derivative satisfies
\[
 \sum_i \left| \pi_i \left(h_i-\sum_j\pi_jh_j\right)\right|
 \le 2\|h\|_\infty .
\]
Thus the map is $2$-Lipschitz from maximum norm to $\ell_1$. On states within one of the above bounded sets in maximum norm, score formation and the entire layer are $n^{O(D+1)}$-Lipschitz in maximum norm, by the product rule, convexity and the Lipschitz properties of ReLU and affine maps. The estimates hold uniformly for polynomially many keys.

Fix $\eta=n^{-c'(D+1)^2}$ for a sufficiently large constant $c'$. Simulate a head on the presently reconstructed states. Send block maxima rounded within $\eta$, also including the receiver's local maximum when forming the global shift. Let $a$ be that common approximate maximum. Each stabilized weight is at most $e^\eta$ and the total is at least $e^{-\eta}$. Each block can send its denominator and all weighted value sums within $\eta$ per coordinate. The number of contributing blocks is polynomial in $n$. Thus the resulting division has error at most $n^{O(D+1)}\eta$ relative to evaluating the head exactly on these reconstructed states, in the sense of absolute error per coordinate. Shifting by a common approximate maximum introduces no further error in the exact ratio. The total error after $D$ layers, including readout, is bounded by $n^{O((D+1)^2)}\eta$, by induction using the preceding Lipschitz bounds. Taking $c'$ large ensures the induction stays within distance one and the readout errors are below half the prescribed margin. Replication of histories does not amplify errors: each row uses a single causal path.

These are deterministic finite messages of $O((D+1)^2w)$ bits per scalar. A player's real-valued local computations may equivalently be given as tables of finite replies on finite inputs and finite histories. The protocol does not send real constants. Applying Lemma~\ref{lem:transfer} with the extra $(D+1)^2$ factor in bandwidth adds only $O(\log(D+1))$ to $\log B$, already absorbed by the $L^2$ term in the proof of Theorem~\ref{th:hist}. Local path recovery uses only signs at reached prefixes. Consequently the same depth lower bound holds with no change to $64^{2D}$, up to an overall constant.

\subsection{Boolean constructions and prefix simulation}\label{app:real-tree}
A polynomial score penalty can enforce a designated address up to exponentially small error. If the desired keys all have score zero and every other key scores at most $-n$, the total undesired probability is at most $n^{O(1)}e^{-n}$. Use the clipped ramp
$\operatorname{clip}(x)=\operatorname{ReLU}(x)-\operatorname{ReLU}(x-1)$.
An address read of a bit becomes exact by clipping an affine rescaling with a transition interval inside $(1/4,3/4)$. In the lookup head of Lemma~\ref{lem:alg}, the zero and nonzero cases are separated by $1/(n+1)$ before the leakage, so a ramp with transition interval $[1/(4(n+1)),1/(2(n+1))]$ suffices. These steps restore exact bits after every Boolean operation, even for a growing number of levels. This proves the real upper bounds for the witness, including the width and depth budgets.

For an arbitrary fixed-depth real source in Theorem~\ref{th:tree}, every source coordinate is polynomially bounded on all forced paths. Put an additional score gap of at least $n$ between any extraneous key and the largest allowed key. The auxiliary tags are copied exactly. At equal incoming states the leakage changes the output by at most a polynomial times $e^{-n}$. Induction with the fixed-depth Lipschitz estimate above makes every prediction logit exponentially close to its forced-path value. A polynomial-slope ramp centered at the threshold returns the exact prediction at every reached prefix. It may give a number in $[0,1]$ elsewhere.

The true leaf passes every test. On any other leaf the first divergent decision follows a reached prefix. That one comparison fails exactly after the address read and a ramp, regardless of later fractional predictions. For tests $a_i\in[0,1]$, $\operatorname{ReLU}(1-\sum_i(1-a_i))$ is one if all pass and zero if any test is zero. The final selection, followed by clipping, therefore produces the exact bit. Retained decisions use the same reached-prefix ramp. The compiled decoder can use threshold $1/2$ on exact bits. The same proof covers interleaving and pruned trees containing all actual paths.

\subsection{Local analytic operations using ordinary heads}\label{app:real-ops}
We give details because the real packing argument cannot use bit extraction by rounding. Let $k$ and $u$ be any fixed positive constants. The desired uniform error in each primitive is $n^{-k}$ and all scalar inputs are bounded in magnitude by $n^u$. Each construction uses constant depth, polynomially bounded parameters and polylogarithmic width per scalar operation.

\paragraph{Sigmoid and exponential.}
At a receiving row at or after $n$, use two physical keys, at $1$ and $n$, selected by positional tags. Give them scores $0,x$ and values $0,1$. Give other keys value zero and score $-n$. This realizes $\sigma(x)=e^x/(1+e^x)$ to error at most $n^{O(1)}e^{-n}$, using only an affine query coordinate. For $x\le c$ with $c$ constant, $A\sigma(x-\ln A)$ differs from $e^x$ by at most $e^{2c}/A$. Choose $A$ a sufficiently large power of $n$. The term from the suppressed keys remains negligible.

\paragraph{Product.}
For $|z|\le2n^u$, choose $\delta=n^{-v}$ small enough that $|\delta z|\le1$ and $\delta^2 n^{4u}=o(n^{-k})$. Then
\[
 (e^{\delta z}+e^{-\delta z}-2)/\delta^2=z^2+O(\delta^2 z^4).
\]
Use exponential accuracy $o(n^{-k}\delta^2)$ and polarization of the squares at $x+y$ and $x-y$. This gives multiplication without assuming an extra activation function.

\paragraph{Reciprocal.}
For $n^{-u}\le x\le n^u$, use $1/x=\int_0^\infty e^{-tx}\,dt$. Truncate below $\alpha=n^{-k-3}$ and above $\beta=n^{u+k+3}$. The two omitted integrals sum to $o(n^{-k})$. Partition $[\alpha,\beta]$ into $O(\log n)$ intervals $[a,a']$, $a'\le2a$. For an integer $r=\ceil{C\ln n}$ take a positive quadrature formula on each interval, exact on polynomials through degree $r$, with at most $r+2$ nodes and weights summing to the interval length. Such a formula exists because the mean of the continuous moment curve $(1,t,\ldots,t^r)$ lies in its compact convex hull, and Carath\'eodory's theorem applies. Nodes and weights are fixed by $n$, independent of $x$.

For a constant $K>u+2k+6$, on intervals where $ax>K\ln n$ both the integrand and its sampled values are at most $n^{-K}$. Otherwise $0\le tx\le2K\ln n$. Taylor's theorem for $e^{-y}$ on $y\ge0$ gives uniform degree-$r$ error at most
$(2K\ln n)^{r+1}/(r+1)!\le n^{-K}$ for sufficiently large $C$. Thus the sum of quadrature errors is bounded by $2\beta n^{-K}$. Each node uses one approximation to the exponential of a nonpositive affine function, with accuracy $n^{-K}$. There are $O(\log^2 n)$ nodes. The fixed coefficients are polynomially bounded. This gives the claimed reciprocal accuracy.

\paragraph{An approximate maximum.}
For polynomially many real scores $s_i$ of polynomial size, put
\[
 r_i=\operatorname{ReLU}\left(1-\sum_j\operatorname{clip}(s_j-s_i)\right).
\]
Every maximizing score has $r_i=1$, and positive weights occur only within one of the maximum. The weighted average $\sum r_i s_i/\sum r_i$ is within one of the maximum. The denominator is at least one. Products and reciprocal as above give an approximation $a$ within two of the maximum. No tie separation is needed.

\subsection{Combining real and virtual keys}\label{app:real-pack}
Use the layout of Appendix~\ref{app:packing}, with real addresses for the actual input bits restored to exact bits by ramps. The virtual scores are dot products computed locally by the approximate product construction. Compute $a$ within two of the maximum over the \emph{virtual keys alone}. There is at least one such key because attention includes the current position. In the following identity use exact scores and arithmetic for clarity. Let $R=\sum_{j<n}e^{s_j}$ on the real prefix. A physical head with an extra key of score $a$ at position $n$ supplies the coordinates
\[
 y_0=\frac{e^a}{R+e^a},\qquad y_1=\frac{\sum_{j<n}e^{s_j}v_j}{R+e^a}.
\]
Use value $(1,0)$ at the anchor and $(0,v_j)$ elsewhere on the real prefix. Suppress all nonreal keys other than the anchor by a score below all relevant scores by $n$. For virtual indices $J$ set $E_i=e^{s_i-a}$. The exact merged value is
\[
 \boxed{\displaystyle
 \frac{y_1+y_0\sum_{i\in J}E_i v_i}
      {1-y_0+y_0\sum_{i\in J}E_i}.}
\]
The identity holds for every $a$. In particular it never divides by $y_0$, which can be exponentially small. If the approximate scores used to choose $a$ are within one of the exact scores, then each $E_i\le e^3$ and some $E_i\ge e^{-3}$. The denominator is at least $e^{-3}$, uniformly in the real prefix. The mathematical exponentials of unshifted scores need never be stored.

Use the same computed $a$ in both the physical head and the local exponentials. Local errors can be made $n^{-k}$ for arbitrary fixed $k$. Indeed all intermediate operands have polynomial magnitude, relevant reciprocals are on intervals bounded away from zero by at least an inverse polynomial, and intermediate approximation errors can be decreased by any polynomial factor. For example one may clip the final denominator from below at $e^{-3}/2$. There are a constant number of successive primitive types per layer and at most polynomially many parallel summands. The chosen shift need not vary smoothly because the identity holds pointwise for the chosen shift. Hence the error in simulating a layer on its current inputs can be made smaller than any prescribed inverse polynomial. At fixed depth the Lipschitz estimate of Appendix~\ref{app:errors} controls the propagated error. Use the readout margin and then a ramp at each actual step. Induction over physical steps uses exact already generated bits, without compounding a numerical error through the chain. This proves Theorem~\ref{th:pack} for the real model.

The real construction uses $O(1)$ extra attention layers per source layer. It does not prove exact equality of real hidden states. It preserves the externally emitted bits. The polynomial magnitudes in the proof, including the reciprocals' quadrature parameters, are allowed to depend on the source bounds and fixed depth.

\section{Parallel resources and interleaving}\label{app:product}
\paragraph{Wiring for Theorem~\ref{th:product}.}
Let $r=n+t$ and let $Q=\min(P+1,2^{b-t})$. Use the physical rows $r,\ldots,r+Q-1$ to store groups of candidates. The original rows before $r$ run the source decoder. For generation steps before $r$, route its prediction directly to the final readout, clipping to a bit at the end. In every group row, read the symbol at $r$ by address, including when $t=0$. Use the packing layout with anchor $r$ and real prefix $1,\ldots,r-1$. Every copy simulates a forced sequence consisting of the true state initialization at $r$ and the guessed $b-t$ subsequent input symbols with their original position vectors. Only the anchor tag and original real-key channels are needed at physical keys. In particular, no other group row is a source of virtual states. In the real case any suppressed mass from the polynomially many groups is exponentially small. Width counts all replicated heads, their key and value channels, the input guess bits, and the local circuitry. Each copy contributes only a polylogarithmic amount. Extra group slots beyond the last guess are flagged inactive.

Compare the successive candidate bits with their predictions at the previous slots. Terminal predictions are the candidate answers. In real arithmetic the ramps in Appendix~\ref{app:real-tree} ensure that all failing candidates have validity exactly zero despite possible fractional outputs at other slots. Gate each answer by its validity, sum validities and gated answers separately within each group, and retain the two bits. At most one candidate anywhere is valid. The final row attends to the group with validity one, using a gap and a ramp as before. It can select its own group. If $b=t$ the unchanged source suffices. This construction spends more local computation than the shared-prefix tree but uses the product of the available rows and per-row width.

\paragraph{Compiling an interleaved tape.}
For $t=O(\log n)$ and polynomially many scheduled blanks, the full schedule can be compiled with $U-1$ positions if the prefix set is given as nonuniform position data. Order the nonempty prefixes by physical tape length. Encode only generated bits so far in the paired ancestor coordinates of Theorem~\ref{th:tree}. A blank contributes no bit. Equal decision strings with different physical lengths are comparable because decision times are fixed. For visible keys, zero mismatches characterize precisely the path, including runs of blanks. Copy the appropriate virtual embedding at each row. At each leaf use $t$ heads to read the predictions at the physical depths immediately before each decision. A level address can use paired binary equality on the physical depth. Verification and selection work exactly as in Theorem~\ref{th:tree}. The unpruned schedule tree needs at most $(1+t+P)2^t-1$ blanks.

\paragraph{Blank hierarchy.}
Write $\mathcal P(x)=\mathcal H(0,2^x,0)$, $0\le x=O(\log n)$. Then
\[
 \mathcal P(x)\subseteq\mathcal P(y)
 \quad\Longleftrightarrow\quad x=O(y+\log\log n).
\]
Necessity follows by $\cotb(x)\subseteq\mathcal P(x)$ and Theorem~\ref{th:replace}. To see sufficiency when $y$ oscillates, split lengths by $y\ge\lambda$. On those lengths compare powers directly. Otherwise $x=O(\lambda)$ and the entire source tape fits in polylogarithmic width by Theorem~\ref{th:pack}. Nonuniform selection and taking the maximum of the two constant depths yields one family. The same compilation of an interleaved schedule gives $\mathcal H(s,p_0,0)\subseteq\mathcal P(\ceil{s+\log(p_0+1)})$ whenever the exponent argument is at least $\lambda$; for smaller arguments use packing after expanding the whole tree. No converse asserting that arbitrary wide circuits can be replaced by short chains is needed.

\section{Word feedback and a fixed schedule}\label{app:words}

\paragraph{Alphabet.}
The simultaneous-bit version has $k$ scalar output coordinates, with the same threshold rule as the answer. In the real model the external margin applies to each reached coordinate. For the upper bounds these coordinates can be exact bits $x_i$. The affine score $\sum_{i:c_i=1} x_i + \sum_{i:c_i=0}(1-x_i)$ uniquely selects the intended codeword $c$ with gap one among all $2^k$ choices. The chosen embedding supplies $c$ and positional data. In the alternative vocabulary formulation the readout and embedding tables can have $2^k$ rows, which is polynomial. The lower bounds still hold for arbitrary such affine output scores and input codebooks with the same magnitude bounds, a deterministic fixed tie rule on the grid, and an inverse-polynomial winning gap at reached real decisions. The $2^k$ scores are evaluated locally by the last player. No vocabulary-sized vector has to be sent. The model charging all logits to width should instead use the simultaneous-bit version.

\paragraph{The two protocol costs.}
Write $t',P'$ for actual scheduled counts. In the parallel simulation the index of a virtual prefix determines all its forced word embeddings. Each possible next symbol has at most $2^k$ choices, so $U\le(1+t'+P')2^{t'k}$. The number of rows charged is independent of the alphabet once the prefix set is known. If the last decision is followed by blanks they are included in the tape. All $s$ choices of the requested output bit are run in parallel.

For the sequential simulation set $L=2D(t'+1)$ and use the embedding in Appendix~\ref{app:cpw} for that $L$. In the first pass include the blanks before the first word. After each group of $2D$ epochs, append the predicted word for each bit-index copy and any subsequent blanks. Repeat on the resulting actual prefix, ending with the final answer pass. The other players can restart the layer computation from their inputs. All new rows belong to the last player. The symbol for a new row is computed from the old transcript, including only the outputs from the preceding pass. A maximum of $s(4w+t'+P')$ receiving rows there suffices per pass. Thus we may use bandwidth
\[
 B=\max(2,\ceil{C_1(1+t'+P')(M+1)w^3(D+1)^2}).
\]
The grid case can omit the last factor. For reals, fresh computation on previously recovered exact symbols lets us apply Appendix~\ref{app:errors} to each pass separately. As in Theorem~\ref{th:hist}, $b<2^{L+1}C_0 8^L(\log B+L^2)$. Absorb $\log(D+1)$ into $L^2$ and use $M\le m w^{O(1)}$. Replacing $t',P'$ by the upper budgets proves the displayed sequential bound. The two simulations may use different embeddings. The input specification of $F_b$ is the same and the solver must work on both.

\paragraph{Implementing the upper bound.}
Set $\ell=\min(r,h)$ on a valid instruction. If $\ell=0$ there are no intermediate frontiers. Otherwise there are $q_*=\floor{(\ell-1)/d}$, after levels $d,2d,\ldots,q_* d$ counted from the leaves. At depth $id$ above the leaves the frontier has $2^{h-id}s\le 2b/2^{id}$ bits. Use the increasing node order and consecutive low-to-high bits within each word. Pad the last chunk of a frontier with zeros. If $tk>J$, then $q_*<(t+1)/2$ and hence $q_*\le\floor{t/2}$. The sum of the ceilings is at most $q_*+2b/(k(2^d-1))\le t$. If $tk\le J$ then $r\le O(1+\log^+(b/(tk+J)))$, so the direct computation through $\ell$ levels is affordable. In either case the sum of the actual words needed is also at most $b$, since the frontiers are disjoint sets of internal nodes and every emitted nonpadding chunk contains at least one bit.

Use the same number $\min(t,b)$ of physical decisions on every input, filling all unused positions with zeros. At the current row retrieve the instruction and earlier words by address. The physical row number and the triple $(h,s,q)$ determine which frontier and which chunk to compute. The number of shape and scheduling choices is polynomial in $w$. These tests can be run in parallel, as in Appendix~\ref{app:format}. For each needed group use at most $d$ levels of table lookup. Every chunk of a given frontier depends only on the preceding complete frontier or the leaves. It can be computed from scratch without using any as yet unwritten chunk. At and after the last decision the same decoder computes the final group and tests the top guesses in parallel. Disable the final answer on invalid instructions.

When the position budget attains $J_0$, assign one guess to each of $2^{\min(b,J_0)}$ rows starting at the last retained position. The required blanks are at most $P$. Each row can read all decisions and every record. When the width term attains $J_0$, use at most $m+1$ simultaneous copies in the last row. When $\lambda$ attains $J_0$, at most $2w$ copies suffice. In every case require zero unused bits and select the unique consistent trace by a head across rows or by local summation within the row. Even if $\ell=h$, the root is computed directly and dummy guesses can be ignored. This is a fixed schedule and every pass uses the same depth and weights. The threshold for binary decisions is the special case $k=1$.

\section{A hierarchy at each word size}\label{app:hierarchy}

We hold the word size $k=k(n)$ fixed in the comparison, and use simultaneous bit readouts with codeword embeddings. Let $\cotb_k(t)$ allow $O(t)$ intermediate words, no blanks, fixed depth and polylogarithmic width. We let $\cotb_k(0)$ be the direct class. It does not depend on $k$. All budgets are nonnegative integer functions, and $1\le k\le Cw$.

\begin{theorem}[Short word chains]\label{th:words}
If $u=O(w/k+\lambda)$ and $v$ is any polynomially bounded budget, then
\[
 \cotb_k(u)\subseteq\cotb_k(v)
 \quad\Longleftrightarrow\quad u=O(v+1+\lambda/k).
\]
Failure of inclusion is witnessed by a family in $\ac$. Thus the exact collapse threshold to direct prediction is $O(1+\lambda/k)$ steps in this range.
\end{theorem}
\begin{proof}
First consider lengths on which $u\le A(1+\lambda/k)$ for a constant $A$. If $k\le\lambda$, the entire output tape uses $O(\lambda)$ bits. Enumerate each word's $2^k$ possible codes, and check the entire forced tape in parallel in row $n$ as in Theorem~\ref{th:product}. The number of candidates is polylogarithmic. Test all bits of a simultaneous decision against their predicted values. The first divergent word contains an actual disagreeing bit, sufficient also in the real model. This yields a direct decoder.

If $k>\lambda$, the number of words is bounded by a constant. Unroll these decisions in depth inside row $n$. Simulate the prefix up to the next word by the packing construction, retaining the original input at $n$ and the already generated virtual words. Threshold each of the $k$ bits locally by a grid test or a margin ramp and use these exact bits in the next simulation. The real prefix rows $1,\ldots,n-1$ can restart each copy from their saved input embeddings. Each pass costs constant depth, so a constant number of copies suffices. This step uses the simultaneous-bit interface. It would not automatically implement an arbitrary argmax table of polynomial size in polylogarithmic local width.

If $u\le C'(v+1+\lambda/k)$, on lengths with $v\ge1+\lambda/k$ keep the source as it is, and on the other lengths use the preceding direct construction. Nonuniformity permits these length-dependent choices with one depth bound.

Conversely suppose $u/(v+1+\lambda/k)$ diverges along a subsequence. Use as trace budget
\[
 b_*=\min\big(\floor{(\log n)/2},\ ku,\ \lambda\,2^u\big).
\]
Give the zero answer when $b_*=0$. This family is independent of the target depth. Since $b_*\le ku$ and $b_*\le\lambda 2^u$, Theorem~\ref{th:depth} gives $F_{b_*}\in\cotb_k(u)$: use $t=u$, $P=0$, $m=1$. Also $F_{b_*}\in\ac$. Along the subsequence we have $u\to\infty$ and $ku/\lambda\to\infty$, so $b_*/\lambda\to\infty$. Every fixed-depth solver there must have
\[
 t=\Omega\big(b_*/k+\log(b_*/\lambda)\big)
\]
by the two lower bounds in Theorem~\ref{th:depth}. The hidden constants can depend on that solver. If the first entry of the minimum is active, this is $\Omega(w/k+\lambda)=\Omega(u)$ by the range assumption. If the second is active the first term gives $\Omega(u)$. If the third is active the logarithmic term gives $\Omega(u)$. Every case contradicts $t=O(v)$ on the subsequence.
\end{proof}

For binary generation the comparison extends through order $\log n$. For $k=\Theta(\log n)$ it extends through order $\log\log n$, and already separates every unbounded budget in that range from direct prediction. The restriction on $u$ is needed for the stated argument: the witness contains only $O(\log n)$ trace bits. No step hierarchy beyond that range or for arbitrary learned output tables is asserted.

The collapse criterion alone extends to every polynomially bounded $u$. If $u/(1+\lambda/k)$ is unbounded, truncate $u$ to $\min(u,\ceil{w/k+\lambda})$. The ratio is still unbounded since $(w/k+\lambda)/(1+\lambda/k)$ diverges uniformly over the allowed word sizes. The truncated lower bound suffices by inclusion.

\section{Finite checks and failure controls}\label{app:checks}

These deterministic checks exercise individual proof steps. They do not establish any asymptotic lower bound, test the communication theorem, or train a language model. All scripts in the accompanying package use the Python standard library. We observed the following results.

\begin{center}
\begin{tabular}{lrr}
\toprule
Check & Instances & Disagreements\\
\midrule
Signed word decomposition & 24,606 & 0\\
Grid attention packing and block sums & 1,000 & 0\\
Forced row states in interleaved prefix trees & 3,612 & 0\\
Final leaf selection & 248 & 0\\
Tree cuts with exhaustive top guesses & 560 & 0\\
Small path embeddings & 28 & 0\\
Real attention packing, error threshold $10^{-11}$ & 36 & 0\\
Frontier budget checks & 66,528 & 0\\
Word packing and value recovery & 594 & 0\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{What was tested.}
The grid script represents scores and values as integer codes. It checks exponential rounding at two decimal precisions, uses exact integer arithmetic thereafter, and compares the packed scalar head with direct evaluation. The sample includes $217$ cases where every real-prefix weight vanishes, $207$ with ties for the largest score and $320$ with opposite signs of the two partial numerators. Counts can overlap. It separately runs a three-layer scalar attention recurrence on all forced prefixes for schedules of lengths one through five. It checks all states on the actual path as well as off-path states. The embedding test uses small domains in place of the infeasibly large lower-bound sizes and checks the indexing of each fresh component. It gives no hardness evidence by itself.

The real test uses 86-digit decimal arithmetic and a concrete 16-node Gauss--Legendre rule on each of 69 dyadic intervals. It compares the anchored identity with a directly stabilized average, approximating scalar products and reciprocals as in Appendix~\ref{app:real-ops}. One anchor probability was below $10^{-500}$, and the largest observed absolute error was below $10^{-11}$. The test omits the exponentially suppressed keys in the two-key primitive and evaluates its sigmoid directly. It is a check of the local arithmetic and normalization identity. It does not measure the cost of simulating a full network. The frontier tests check the schedule inequalities, then compare the chunked implementation of the bottom levels and the reconstructed root against direct evaluation. The separate small exhaustive check verifies the top guesses.

\paragraph{Negative controls.}
Averaging two separately normalized outputs at equal weight disagreed in $926$ of the $1{,}000$ grid cases. Disabling cross-branch penalties changed $3{,}088$ of $3{,}612$ final forced row states. Replacing all fresh components by zero changed $20$ of $28$ small embedding answers. These counts concern deliberately chosen diagnostics and have no interpretation as a population error rate.

\end{document}